\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp price-crossing bounds for All-or-Nothing dynamics in multi-unit markets},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91A10, 91B26},
  pdfkeywords={Walrasian dynamics, All-or-Nothing mechanism, envy-free pricing, multi-unit markets, best-response convergence, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{base_markets}{80}{%
  \ifstrequal{#1}{constructed_markets}{141}{%
  \ifstrequal{#1}{constructed_moves}{32{,}921}{%
  \ifstrequal{#1}{ex_balanced_price}{15}{%
  \ifstrequal{#1}{ex_init_price}{41}{%
  \ifstrequal{#1}{ex_moves}{21}{%
  \ifstrequal{#1}{ex_peak_tier2}{18}{%
  \ifstrequal{#1}{ex_peak_tier3}{24}{%
  \ifstrequal{#1}{ex_total_down}{27}{%
  \ifstrequal{#1}{small_bid_max}{4}{%
  \ifstrequal{#1}{small_edges}{247{,}356}{%
  \ifstrequal{#1}{small_graphs}{864}{%
  \ifstrequal{#1}{split_markets}{61}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{base_markets}{eighty}{%
  \ifstrequal{#1}{constructed_markets}{one hundred forty-one}{%
  \ifstrequal{#1}{constructed_moves}{thirty-two thousand nine hundred twenty-one}{%
  \ifstrequal{#1}{ex_balanced_price}{fifteen}{%
  \ifstrequal{#1}{ex_init_price}{forty-one}{%
  \ifstrequal{#1}{ex_moves}{twenty-one}{%
  \ifstrequal{#1}{ex_peak_tier2}{eighteen}{%
  \ifstrequal{#1}{ex_peak_tier3}{twenty-four}{%
  \ifstrequal{#1}{ex_total_down}{twenty-seven}{%
  \ifstrequal{#1}{small_bid_max}{four}{%
  \ifstrequal{#1}{small_edges}{two hundred forty-seven thousand three hundred fifty-six}{%
  \ifstrequal{#1}{small_graphs}{eight hundred sixty-four}{%
  \ifstrequal{#1}{split_markets}{sixty-one}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{tightness_table}{%
$d=1,\; b=1$ & $4$ & $3$ & $5$ & $4$ & $3$ \\
$d=2,\; b=1,\; n_2=1$ & $6$ & $6$ & $12$ & $11$ & $9$ \\
$d=2,\; b=1,\; n_2=2$ & $8$ & $9$ & $21$ & $20$ & $15$ \\
$d=3,\; b=1,\; (n_2,n_3)=(1,1)$ & $8$ & $15$ & $28$ & $27$ & $21$ \\
$d=3,\; b=1,\; (n_2,n_3)=(2,2)$ & $12$ & $33$ & $81$ & $80$ & $51$ \\
$d=4,\; b=1,\; (n_2,n_3,n_4)=(1,1,1)$ & $10$ & $39$ & $64$ & $63$ & $45$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Price-crossing bounds for All-or-Nothing dynamics]{Sharp price-crossing bounds for All-or-Nothing dynamics in multi-unit markets}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1712-08910-walrasian-dynamics-in-multi-uni-synthesis}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-24-000263, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We resolve Open~1 of Br\^anzei and Filos-Ratsikas for minimum envy-free All-or-Nothing dynamics in multi-unit markets ($n,m\ge 1$, public budgets $B_i>0$, values $v_i\ge 0$, utility $(v_i-p)x_i$, tick $\delta>0$, fixed index priority, literal or capped ties). Any strictly improving unilateral move from nonnegative bids maximizes utility over nonnegative bids and is an entry ($q<v_i$) or exit ($p>v_i$). With counts $n_v$, $P(a)=\prod_{v>a}(1+n_v)$ ($a\in\mathbb{R}$), $P=\prod_v(1+n_v)$, crossings $U(a),D(a)$, first all-fit index $K$, every strict-improvement path satisfies $U(a)\le P(a)-1$, $D(a)\le P(a)$, $C=\sum_i D(v_i)\le P-1$, $\sum_i U(v_i)\le P-1-n$, $\le P(v_i)$ runs per direction per buyer, length $\le 2K(P-1)$; maximal paths reach pure Nash equilibrium. For $d\ge 1$, positive upper counts, $b\ge 1$, a two-bid tie-free integer path (choosing values, bottom count) attains tier/total bounds plus decrease-run equality for upper, $\ge b$ bottom buyers. For $1\le d\le n$, max downward crossings $F(n,d)$ satisfy $1+F(n,d)\le(1+n/d)^d$, $\log(1+F(n,d))=\Theta(d\log(1+n/d))$ ($n\ge 8$), $F(n,d)=\Theta_d(n^d)$. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1712-08910-walrasian-dynamics-in-multi-uni-synthesis}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Consider a multi-unit market with $m \ge 1$ identical indivisible units and $n \ge 1$ buyers. Each buyer $i \in \{0, \dots, n-1\}$ has true unit value $v_i \ge 0$, public budget $B_i > 0$, and bid $s_i \ge 0$. Prices are positive integer multiples of a tick $\delta > 0$, with supply-capped demand $d_i(r) = \min(m,\, \lfloor B_i / r \rfloor)$ at $r > 0$.
Under the minimum envy-free \emph{All-or-Nothing} mechanism of Br\^anzei, Filos-Ratsikas, Miltersen, and Zeng~\cite{branzei2017} (\S 3) and Br\^anzei and Filos-Ratsikas~\cite{branzei2019} (\S\S 2, 5, Definition~7), a grid price $r = k\delta$ ($k \ge 1$) is \emph{envy-free} for $s$ if some $x \in \mathbb{N}^n$ with $\sum_i x_i \le m$ grants $x_i = d_i(r)$ for $s_i > r$, $x_i = 0$ for $s_i < r$, and $0 \le x_i \le d_i(r)$ for $s_i = r$. Restricting prices to a discrete domain (here positive multiples of $\delta > 0$) is motivated by continuous-price non-existence~\cite{branzei2017} (Lemmas~1 and~4): for $m = 2$, $v = (3, 3)$, $B = (2, 2)$, the envy-free price set is $(1, \infty)$ (positive trade on $(1, 2]$, zero allocation above $2$), which has no minimum. Since tied buyers accept zero, envy-free feasibility at $r$ is equivalent to $\sum_{i : s_i > r} d_i(r) \le m$. The mechanism chooses the least positive envy-free grid price $p = k^*\delta$, fills all above-price demands $d_i(p)$, gives below-price buyers zero, and scans tied buyers ($s_i = p$) in fixed index order $0, \dots, n-1$, granting buyer $i$'s tied request---the literal floor $\lfloor B_i / p \rfloor$ in the displayed rules of~\cite{branzei2017,branzei2019}, or the supply-capped variant $d_i(p)$ motivated by their demand-set definition---if it fits in remaining supply, and skipping buyer $i$ otherwise. Since $x_i \le \lfloor B_i / p \rfloor$, outcomes stay within budget, with utility $u_i(s) = (v_i - p)\,x_i$.

Multi-unit envy-free pricing with budgeted buyers builds on~\cite{guruswami2005,dobzinski2012,feldman2012}, alongside combinatorial revenue approximation~\cite{markakis2020} and proportional dynamics~\cite{branzei2021}. In~\cite{branzei2019} (\S 5, p.~18, Open~1), Br\^anzei and Filos-Ratsikas prove best-response convergence from any initial profile for $n = 2$, conjecture it for any number of buyers, and ask: \emph{``Does the best response dynamic of the All-or-Nothing mechanism converge from any initial profile for any number of buyers?''} Unlike classical potential-game termination~\cite{monderer1996}, All-or-Nothing dynamics lack an obvious global scalar potential; we resolve Open~1 unconditionally for all $n \ge 1$ via sharp simultaneous threshold-crossing bounds along arbitrary strict-improvement paths (including overbidding and arbitrary mover order).

\subsection{Main Theorems}

For a valid market $M$ ($n, m \ge 1$, $\delta > 0$, $B_i > 0$, $v_i \ge 0$, literal or supply-capped ties), let $t_1 < \dots < t_d$ be its distinct true values with multiplicities $n_1, \dots, n_d \ge 1$ ($\sum_{j=1}^d n_j = n$). For $a \in \mathbb{R}$, set $P(a) = \prod_{j : t_j > a} (1 + n_j)$ (empty product $1$) and $P = \prod_{j=1}^d (1 + n_j)$, and let $K = \min\{k \ge 1 : \sum_{i=0}^{n-1} d_i(k\delta) \le m\}$. Along any finite unilateral strict-improvement path $(s^{(0)}, \dots, s^{(L)})$ from $s^{(0)} \ge 0$ with prices $p_t = p(s^{(t)})$, define $U(a) = |\{t : p_t \le a < p_{t+1}\}|$, $D(a) = |\{t : p_{t+1} \le a < p_t\}|$, and buyer-weighted totals $C = \sum_{i=0}^{n-1} D(v_i)$ and $\sum_{i=0}^{n-1} U(v_i)$. All $6$ principal theorems and $2$ supporting corollaries below ($8/8$ compared declarations in \texttt{Walrasian\penalty5000{}All\penalty5000{}Or\penalty5000{}Nothing}) are proved unconditionally in pure-kernel Lean~4 with zero external hypotheses.

\begin{highlightbox}
\begin{theorem}[Best-Response and Entry/Exit Dichotomy]\label{thm:dichotomy}
In any valid market $M$, every unilateral strict-improvement step $s \to s'$ by buyer $i$ from nonnegative bids maximizes $i$'s utility over all nonnegative real bids $b \ge 0$, and has one of two forms:
\begin{enumerate}
  \item \emph{Profitable entry:} $x_i(s) = 0 < x_i(s')$, $s_i \le p(s) \le p(s') \le s'_i$, $s_i < s'_i$, and $p(s') < v_i$; or
  \item \emph{Loss-escaping exit:} $x_i(s) > 0 = x_i(s')$, $s'_i \le p(s') \le p(s) \le s_i$, $s'_i < s_i$, and $p(s) > v_i$.
\end{enumerate}
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Simultaneous Threshold-Crossing Bounds]\label{thm:threshold}
Along any valid strict-improvement path in a valid market $M$ and for every real threshold $a \in \mathbb{R}$,
\[
  U(a) \le P(a) - 1 \qquad \text{and} \qquad D(a) \le P(a).
\]
\end{theorem}
\end{highlightbox}

\begin{corollary}[Buyer-Weighted Total Crossings]\label{thm:total}
Along any valid strict-improvement path in a valid market $M$,
\[
  C = \sum_{i=0}^{n-1} D(v_i) \le P - 1 \qquad \text{and} \qquad \sum_{i=0}^{n-1} U(v_i) \le P - 1 - n.
\]
\end{corollary}

\begin{theorem}[Per-Buyer Monotone Run Bounds]\label{thm:runs}
Along any valid strict-improvement path in a valid market $M$, in the subsequence of buyer $i$'s own moves, the number of maximal runs of bid increases and the number of maximal runs of bid decreases are each at most $P(v_i)$.
\end{theorem}

\begin{highlightbox}
\begin{theorem}[Global Move Bound and Pure Nash Convergence]\label{thm:nash}
For every valid market $M$, we have $K \ge 1$ and $P \ge 2$, every valid strict-improvement path has length at most $2K(P - 1)$, and every nonnegative initial bid profile $s^{(0)} \ge 0$ reaches a pure Nash equilibrium in at most $2K(P - 1)$ unilateral strict-improvement moves.
\end{theorem}
\end{highlightbox}

\begin{theorem}[Simultaneous Two-Bid Tightness]\label{thm:tightness}
For every integer $d \ge 1$, positive upper-tier counts $n_2, \dots, n_d \ge 1$, integer $b \ge 1$, and either tied-request convention (literal or supply-capped), there exists a valid unit-tick integer market $M$ with $n_1 = b + 3 + \sum_{j=2}^d n_j$, total buyers $n = n_1 + \sum_{j=2}^d n_j$, distinct integer values $t_1 < \dots < t_d$ of multiplicities $n_1, \dots, n_d$, and a tie-free strict-improvement path using only two integer bids that simultaneously attains:
\begin{enumerate}
  \item $U(t_j) = P(t_j) - 1$ and $D(t_j) = P(t_j)$ for every $j \in \{1, \dots, d\}$;
  \item $C = P - 1$ and $\sum_{i=0}^{n-1} U(v_i) = P - 1 - n$;
  \item exactly $P(v_i)$ maximal runs of bid decreases for every buyer with $v_i > t_1$ and for at least $b$ buyers with $v_i = t_1$.
\end{enumerate}
\end{theorem}

For integers $1 \le d \le n$, let $F(n, d)$ denote the maximum attainable buyer-weighted downward crossing count $C = \sum_i D(v_i)$ over all valid $n$-buyer markets with exactly $d$ distinct true values and all valid strict-improvement paths.

\begin{corollary}[Existence and AM--GM Upper Bound for $F(n, d)$]\label{thm:amgm}
For all integers $1 \le d \le n$, the maximum $F(n, d)$ is attained by some valid market and path, and satisfies
\[
  1 + F(n, d) \le \left(1 + \frac{n}{d}\right)^d.
\]
\end{corollary}

\begin{theorem}[Asymptotic Order of $F(n, d)$]\label{thm:asymp}
For all integers $n \ge 8$ and $1 \le d \le n$, let $r = \min(d, \lfloor n/4 \rfloor)$ and $k = \lfloor n / (4r) \rfloor$. There exists a valid unit-tick integer market with $n$ buyers and $d$ distinct true values admitting a tie-free two-bid strict-improvement path with $(1 + k)^r \le 1 + C \le 1 + F(n, d)$. Consequently,
\[
  \frac{d}{64}\log\left(1 + \frac{n}{d}\right)
  \le \log\bigl(1 + F(n, d)\bigr)
  \le d\log\left(1 + \frac{n}{d}\right),
\]
and whenever $n \ge 8d$,
\[
  \left(\frac{n}{8d}\right)^d \le 1 + F(n, d) \le \left(\frac{2n}{d}\right)^d,
\]
so $F(n, d) = \Theta_d(n^d)$ for fixed $d$ and $\log(1 + F(n, d)) = \Theta(d \log(1 + n/d))$ uniformly.
\end{theorem}

The proof proceeds in four steps. First, Section~2 analyzes fixed opponent bids and proves Theorem~\ref{thm:dichotomy}. Second, Section~3 proves the crossing recurrence (Theorem~\ref{thm:threshold}, Corollary~\ref{thm:total}), the run bounds (Theorem~\ref{thm:runs}), and, by a $3$-level bid encoding, the path-length bound (Theorem~\ref{thm:nash}). Third, Section~4 builds additive-price integer markets and the mixed-radix recursion (Theorem~\ref{thm:tightness}). Fourth, Section~5 proves Corollary~\ref{thm:amgm} and Theorem~\ref{thm:asymp}. Sections~\ref{sec:compute} and~7 record computational checks and Lean~4 formalization.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Exact Mechanism (\texttt{aon\_outcome}, \texttt{compute.py})\ }},
  labelposition=topline
]
def aon_outcome(s, budgets, m, cap=False):
    lo, hi = 0, max(budgets) + 1
    while hi - lo > 1:
        r = (lo + hi) // 2
        load = sum(
            min(m, b // r)
            for a, b in zip(s, budgets) if a > r
        )
        if load > m:
            lo = r
        else:
            hi = r
    p = hi
    x = [
        min(m, b // p) if a > p else 0
        for a, b in zip(s, budgets)
    ]
    left = m - sum(x)
    for i, a in enumerate(s):
        if a == p:
            raw = budgets[i] // p
            need = min(m, raw) if cap else raw
            if need <= left:
                x[i] = need
                left -= need
    return p, x
\end{Verbatim}
\end{paperbox}

\section{Winning Against Fixed Opponent Bids}

Fix a valid market $M$ and nonnegative bid profile $s$. Since $B_i > 0$ and $\delta > 0$, all $d_i(k\delta)$ vanish once $k\delta > \max_i B_i$, so $K = \min\{k \ge 1 : \sum_i d_i(k\delta) \le m\} \ge 1$ exists and $1 \le k^*(s) \le K$ (as $\sum_{i : s_i > r} d_i(r) \le \sum_i d_i(r)$).

Call buyer $i$ a \emph{winner} at $s$ if $x_i(s) > 0$ and a \emph{loser} if $x_i(s) = 0$. The literal tied-request rule of~\cite{branzei2017,branzei2019} and the supply-capped variant considered here genuinely diverge on small tied markets: for $n = 2$, $m = 3$, unit tick, $B = (10, 2)$, and $s = (2, 2)$, the minimum envy-free price is $p = 2$, where literal tied requests skip buyer $0$ ($\lfloor 10/2 \rfloor = 5 > 3$) giving $x = (0, 1)$, whereas supply-capped tied requests award $d_0(2) = 3$ giving $x = (3, 0)$. Nevertheless, under both modes every winner receives $d_i(p)$: by definition for $s_i > p$ or supply-capped ties, and for granted literal ties because $\lfloor B_i / p \rfloor$ fits in remaining supply $\le m$, so $\lfloor B_i / p \rfloor = d_i(p)$.

In~\cite{branzei2019} (Appendix~C, pp.~30--31, Lemmas~3--6), Br\^anzei and Filos-Ratsikas note that Lemmas~3--6 hold for any number of buyers, with Lemma~6 identifying the two utility transitions and weak price directions (while $n = 2$ enters in their convergence proof). Theorem~\ref{thm:dichotomy} strengthens this by showing all winning bids against fixed $s_{-i}$ share one winning price and quantity, proving the full bid-ordering inequalities ($s_i \le p \le q \le s'_i$ and $s'_i \le q \le p \le s_i$), showing every strict improvement maximizes utility over all $b \ge 0$ (where multiple optima can coexist), and unifying both tied-request modes.

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}]
Hold all opponent bids $s_{-i}$ fixed. Suppose first that buyer $i$ wins when bidding $h \ge 0$, producing price $w = p(h, s_{-i}) > 0$ and positive allocation $x_i = d_i(w) > 0$. Because the mechanism is feasible at $w$, buyer $i$'s full demand $d_i(w)$ fits together with every opponent's mandatory above-price demand:
\[
  d_i(w) + \sum_{j \ne i : s_j > w} d_j(w) \le m.
\]
Under any replacement bid $b \ge 0$ by buyer $i$, the mandatory above-price load at price $w$ is at most $d_i(w) + \sum_{j \ne i : s_j > w} d_j(w) \le m$, so $w$ remains envy-free under $(b, s_{-i})$. By minimality of the chosen envy-free price, $p(b, s_{-i}) \le w$ for every $b \ge 0$.

Applying this inequality symmetrically to any two winning bids $h, h'$ shows $p(h', s_{-i}) \le p(h, s_{-i}) \le p(h', s_{-i})$, so every winning bid for buyer $i$ against $s_{-i}$ produces the exact same winning price $w$ and exact same winning quantity $d_i(w) > 0$. Thus, as $b$ ranges over all nonnegative reals, buyer $i$'s utility takes at most two values: $0$ (when losing) and $(v_i - w)\,d_i(w)$ (when winning). In particular, any unilateral bid change $s \to s'$ that strictly increases $u_i$ must move from the strictly smaller of these two payoffs to the strictly larger one, and therefore maximizes $u_i$ over all $b \ge 0$.

Now compare a losing bid $l \ge 0$ (producing price $z = p(l, s_{-i})$ and $x_i = 0$) with a winning bid $h \ge 0$ (producing price $w = p(h, s_{-i})$ and $x_i = d_i(w) > 0$). We have already shown $z \le w$. Because $d_i(r)$ is nonincreasing in $r$, $d_i(z) \ge d_i(w) > 0$; if $l > z$, buyer $i$ would be an above-price bidder at $z$ and receive $d_i(z) > 0$, contradicting that $l$ loses. Thus $l \le z$. Conversely, a winner cannot bid strictly below the price, so $w \le h$. Finally, since the allocation rule is deterministic and $l, h$ produce different outcomes, $l \ne h$, and therefore $l \le z \le w \le h$ with $l < h$.

A strict improvement $s \to s'$ must therefore either change loss to win (so $0 < (v_i - w)\,d_i(w)$, giving $w = p(s') < v_i$, $s_i = l \le z = p(s) \le w = p(s') \le h = s'_i$, and $s_i < s'_i$) or change win to loss (so $(v_i - w)\,d_i(w) < 0$, giving $v_i < w = p(s)$, $s'_i = l \le z = p(s') \le w = p(s) \le h = s_i$, and $s'_i < s_i$).
\end{proof}

\section{Crossing Recurrence, Monotone Runs, and Nash Convergence}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Fix a finite strict-improvement path $(s^{(0)}, \dots, s^{(L)})$ with prices $p_t = p(s^{(t)})$ and any real threshold $a \in \mathbb{R}$. Suppose step $t$ is an upward crossing of $a$, meaning $p_t \le a < p_{t+1}$, executed by buyer $i$. Since $p_t < p_{t+1}$, Theorem~\ref{thm:dichotomy} forces step $t$ to be a profitable entry by buyer $i$, so
\[
  s^{(t)}_i \le p_t \le a < p_{t+1} \le s^{(t+1)}_i
  \quad\text{and}\quad
  p_{t+1} < v_i.
\]
In particular, $v_i > a$, and buyer $i$'s bid moves from at most $a$ to strictly above $a$.

Consider any two consecutive upward crossings $t_1 < t_2$ of $a$ executed by the same buyer $i$. Because $s^{(t_1+1)}_i > a$ and $s^{(t_2)}_i \le a$, buyer $i$ must strictly decrease its bid at some intermediate step $r$ with $t_1 + 1 \le r < t_2$. By Theorem~\ref{thm:dichotomy}, step $r$ is a loss-escaping exit by buyer $i$, so $p_r > v_i$. On the other hand, immediately after step $t_1$ we had $p_{t_1+1} < v_i$. Therefore the price moves from strictly below $v_i$ at time $t_1 + 1$ to strictly above $v_i$ at time $r$, which forces at least one upward crossing of $v_i$ at some step $u$ with $t_1 + 1 \le u < r < t_2$. Because the open intervals $(t_1, t_2)$ between consecutive upward crossings of $a$ by buyer $i$ are pairwise disjoint, buyer $i$ can execute at most $1 + U(v_i)$ upward crossings of $a$.

Summing over all buyers with $v_i > a$, grouped by the distinct true values $t_1 < \dots < t_d$ with multiplicities $n_1, \dots, n_d$, gives the recurrence
\[
  U(a) \le \sum_{j : t_j > a} n_j \bigl(1 + U(t_j)\bigr).
\]
Write $P_j = P(t_j) = \prod_{k > j} (1 + n_k)$ and note the telescoping identity
\[
  n_j P_j = (1 + n_j) P_j - P_j = \prod_{k \ge j} (1 + n_k) - \prod_{k > j} (1 + n_k).
\]
We prove $1 + U(t_j) \le P_j$ by downward induction on $j = d, d-1, \dots, 1$. For $j = d$, no buyer has $v_i > t_d$, so $U(t_d) = 0$ and $1 + U(t_d) = 1 = P_d$. For $j < d$, the inductive hypothesis yields
\[
  1 + U(t_j) \le 1 + \sum_{k > j} n_k P_k = 1 + \Bigl(\prod_{k > j} (1 + n_k) - 1\Bigr) = P_j.
\]
Substituting $1 + U(t_k) \le P_k$ into the general inequality for arbitrary $a \in \mathbb{R}$ telescopes the suffix sum $\{k : t_k > a\}$ directly to
\[
  U(a) \le \sum_{k : t_k > a} n_k P_k = \prod_{k : t_k > a} (1 + n_k) - 1 = P(a) - 1.
\]
Finally, let $\chi_t = \mathbf{1}_{p_t > a} \in \{0, 1\}$. At every step $t$, $\chi_{t+1} - \chi_t$ equals $+1$ on an upward crossing of $a$, $-1$ on a downward crossing of $a$, and $0$ otherwise. Summing from $t = 0$ to $L - 1$ gives $U(a) - D(a) = \chi_L - \chi_0 \ge -1$, whence $D(a) \le U(a) + 1 \le P(a)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:total}]
Grouping buyers by distinct true values $t_1 < \dots < t_d$ and applying Theorem~\ref{thm:threshold} and the telescoping sum $\sum_{j=1}^d n_j P_j = P - 1$ gives
\[
  C = \sum_{i=0}^{n-1} D(v_i) = \sum_{j=1}^{d} n_j D(t_j) \le \sum_{j=1}^{d} n_j P_j = P - 1,
\]
and likewise $\sum_{i=0}^{n-1} U(v_i) = \sum_{j=1}^d n_j U(t_j) \le \sum_{j=1}^d n_j(P_j - 1) = (P - 1) - n$.
\end{proof}

Note that a buyer can exit repeatedly without intervening entries, because opponent moves can make it a winner again. For example, with $m = 1$, two buyers of integer budget $H \in \mathbb{Z}_{\ge 4}$ and value $1$, unit tick, and initial bids $(H, H-1)$, the higher bidder repeatedly lowers its bid to one below the other bid until the lower bid reaches $2$, causing $H - 3$ price drops with zero crossings of $1$. Bounding total moves therefore requires tracking maximal monotone runs of each buyer's own bid changes.

\begin{proof}[Proof of Theorem~\ref{thm:runs}]
Fix buyer $i$ of true value $v = v_i$ and restrict attention to the subsequence of steps in which buyer $i$ is the mover. Partition this subsequence into maximal runs of consecutive bid increases (entries) and consecutive bid decreases (exits). Between any two successive runs of bid increases, buyer $i$ must execute a bid decrease: let $t_1$ be the last entry of the first run and $t_2 > t_1$ the ensuing exit. By Theorem~\ref{thm:dichotomy}, $p_{t_1+1} < v$ and $p_{t_2} > v$, so some step $u$ with $t_1 + 1 \le u < t_2$ is an upward crossing of $v$. These intervals $(t_1, t_2)$ are pairwise disjoint, so buyer $i$ executes at most $1 + U(v) \le P(v)$ maximal runs of bid increases.

Symmetrically, between any two successive runs of bid decreases, buyer $i$ executes an entry at some step $t_1$ followed by the first exit of the next decrease run at some $t_2 > t_1$, again forcing $p_{t_1+1} < v < p_{t_2}$ and an upward crossing of $v$ inside $(t_1, t_2)$. Disjointness gives at most $1 + U(v) \le P(v)$ maximal runs of bid decreases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nash}]
Because $n \ge 1$, at least one value tier has $n_j \ge 1$, so $P \ge 2$, and we already noted $K \ge 1$. For any candidate grid price $r = k\delta$ ($1 \le k \le K$), encode buyer $i$'s bid $s_i$ by $\phi_r(s_i) \in \{0, 1, 2\}$ according as $s_i < r$, $s_i = r$, or $s_i > r$.

Consider one maximal run of bid increases by buyer $i$ (value $v = v_i$). Every move in the run is an entry $s_i \le p \le q \le s'_i$ with $s_i < s'_i$ and $q < v$ (Theorem~\ref{thm:dichotomy}). Thus at the new price $r = q < v$, either $s_i < r \le s'_i$ or $s_i = r < s'_i$, so $\phi_r$ strictly increases by at least $1$, while for every $r' \in \{k\delta : 1 \le k \le K,\, k\delta < v\}$, monotonicity $s_i < s'_i$ ensures $\phi_{r'}$ never decreases during the run. Letting $H_i^- = |\{1 \le k \le K : k\delta < v_i\}|$, the sum $\sum_{r < v_i} \phi_r(s_i) \in \{0, \dots, 2H_i^-\}$ strictly increases at every step of the run, so each increasing run has at most $2H_i^-$ moves.

Symmetrically, in any maximal run of bid decreases by buyer $i$, every move is an exit $s'_i \le q \le p \le s_i$ with $s'_i < s_i$ and $p > v_i$, strictly decreasing $\phi_p$ at $p > v_i$ while never increasing $\phi_{r'}$ at any $r' > v_i$. Letting $H_i^+ = |\{1 \le k \le K : k\delta > v_i\}|$, each decreasing run has at most $2H_i^+$ moves.

Because $\{k : k\delta < v_i\}$ and $\{k : k\delta > v_i\}$ are disjoint subsets of $\{1, \dots, K\}$, we have $H_i^- + H_i^+ \le K$. By Theorem~\ref{thm:runs} (in its sharper $1 + U(v_i)$ form) and Theorem~\ref{thm:threshold}, buyer $i$ executes at most $(2H_i^- + 2H_i^+)(1 + U(v_i)) \le 2K(1 + U(v_i))$ moves. Summing over all $n$ buyers and applying Corollary~\ref{thm:total} gives
\[
  L \le 2K \sum_{i=0}^{n-1} \bigl(1 + U(v_i)\bigr) \le 2K(P - 1).
\]
Finally, starting from any nonnegative profile $s^{(0)} \ge 0$, repeatedly extend the path by any available unilateral strict-improvement step (which is also a strict best response by Theorem~\ref{thm:dichotomy}). Because no path can exceed length $2K(P - 1)$, a maximal extension terminates in $L \le 2K(P - 1)$ steps at a profile admitting no strictly profitable unilateral deviation---a pure Nash equilibrium.
\end{proof}

\section{Additive-Price Integer Markets and Simultaneous Tightness}

We first build a gadget converting any subset of active buyers into an exact additive market price with zero ties. Fix unit price tick $\delta = 1$ and assign each buyer $i \in \{0, \dots, n-1\}$ a positive integer weight $w_i \ge 1$. Set $T = \sum_{i=0}^{n-1} w_i$, supply $m = nT + 1$, and budgets $B_i = m w_i$. Restrict bids on the exhibited path to the two integer values $\{1, T + 1\}$, calling a buyer \emph{active} if $s_i = T + 1$ and \emph{inactive} if $s_i = 1$, and keep two designated permanent buyers of weight $1$ always active.

\paragraph{Exact additive price realization.}
At every profile in $\{1, T+1\}^n$ where at least two buyers are active, let $W = \sum_{i \text{ active}} w_i \in [2, T]$. Then the minimum envy-free All-or-Nothing price is exactly $W$, there are no tied bids at $W$, and the winners are precisely the active buyers (under both literal and supply-capped tie-request modes). Indeed, since $2 \le W \le T < T + 1$, no bid equals $W$, so there are no ties and the above-price bidders are precisely the active buyers. At price $W$, each active buyer has $\lfloor m w_i / W \rfloor \ge 1$ (because $m = nT + 1 > T \ge W$ and $w_i \ge 1$) and $\sum_{i \text{ active}} d_i(W) \le \sum_{i \text{ active}} m w_i / W = m$, so $W$ is envy-free.

At price $W - 1 \ge 1$, every active buyer has $w_i \le W - 1$ because at least one other active buyer has positive weight; hence $m w_i / (W - 1) \le m$, so supply capping does not reduce any active floor. Using $\lfloor x \rfloor > x - 1$ for each of the at most $n$ active buyers gives
\[
  \begin{aligned}
    \sum_{i \text{ active}} d_i(W - 1)
    &= \sum_{i \text{ active}} \left\lfloor \frac{m w_i}{W - 1} \right\rfloor
    > \frac{m W}{W - 1} - n \\
    &= m + \frac{m}{W - 1} - n > m,
  \end{aligned}
\]
since $m = nT + 1 > n(W - 1)$. By monotonicity of $d_i(r)$, no price $r \le W - 1$ is envy-free. Thus $p = W$, and the winners are precisely the active buyers.

\begin{proof}[Proof of Theorem~\ref{thm:tightness}]
Fix $d \ge 1$, positive upper-tier counts $n_2, \dots, n_d \ge 1$, and $b \ge 1$. Construct $n = b + 3 + 2\sum_{j=2}^d n_j$ buyers using the additive-price construction above as follows:
\begin{itemize}
  \item $2$ permanent buyers of weight $1$ (always active);
  \item $b$ mobile bottom-group buyers of weight $1$;
  \item for each upper tier $j \in \{2, \dots, d\}$, $n_j$ pairs $(L_{j,q}, R_{j,q})$ ($1 \le q \le n_j$) of a left and a right buyer, both of weight $w_j$ defined recursively by
  \[
    \begin{aligned}
      S_1 &= b,\qquad w_1 = 0, \\
      w_j &= S_{j-1} + w_{j-1} + 2,\qquad S_j = S_{j-1} + n_j w_j \quad (j \ge 2);
    \end{aligned}
  \]
  \item $1$ additional initialization buyer $e^*$ of weight $t_d + 1$, where $M = 2 + S_d$ and $t_j = M + w_j + 1$ for $1 \le j \le d$.
\end{itemize}
Assign true value $t_j$ to every right buyer $R_{j,q}$ of tier $j \ge 2$, and true value $t_1 = M + 1$ to all other buyers (the $2$ permanent buyers, $b$ bottom-group buyers, all $\sum_{j=2}^d n_j$ left buyers, and $e^*$). This yields exactly $t_1 < t_2 < \dots < t_d$ with multiplicities $n_1 = b + 3 + \sum_{j=2}^d n_j$ and $n_2, \dots, n_d$.

Call a state \emph{balanced} if $e^*$ is inactive, all $b$ bottom-group buyers are active, and exactly one member of each pair $(L_{j,q}, R_{j,q})$ is active; every balanced state has active weight $2 + b + \sum_{j=2}^d n_j w_j = M < t_1$.

\emph{Initialization:} Start with $e^*$, all $b$ bottom-group buyers, and all right buyers $R_{j,q}$ active, and all left buyers inactive. Deactivate all right buyers and bottom-group buyers one by one, then deactivate $e^*$. Before each deactivation, $e^*$ is active so the old price exceeds $t_d \ge v_i$, making every deactivation a strict improvement; after $e^*$ deactivates, the price drops to $2 < t_1$. Next, activate all left buyers and all $b$ bottom-group buyers one by one; every resulting price is at most $M < t_1$, so every activation is a strict improvement. The initialization ends in the balanced all-left state, having crossed every tier $t_1, \dots, t_d$ downward exactly once and upward zero times.

\emph{Recursive procedure $\mathrm{Order}(j)$:} Starting from any balanced state in which all pairs of tiers $2, \dots, j$ have their left member active, $\mathrm{Order}(j)$ flips all pairs of tiers $2, \dots, j$ to right-active while leaving all higher pairs untouched and ending balanced. Set $\mathrm{Order}(1)$ to be the empty move sequence. For $j \ge 2$, first run $\mathrm{Order}(j - 1)$, and then for each tier-$j$ pair $(L_{j,q}, R_{j,q})$ in turn execute four steps:
\begin{enumerate}
  \item Activate $R_{j,q}$ (with $L_{j,q}$ still active): the price rises from $M$ to $M + w_j < t_j$, crossing $t_1, \dots, t_{j-1}$ upward since $M + w_j = M + S_{j-1} + w_{j-1} + 2 > t_{j-1}$.
  \item Deactivate all $b$ bottom-group buyers and every active member of all lower pairs (tiers $2, \dots, j-1$, currently right-active by the prior $\mathrm{Order}(j-1)$) one by one. Even after all these removals, the price remains
  \[
    M + w_j - S_{j-1} = M + w_{j-1} + 2 > M + w_{j-1} + 1 = t_{j-1},
  \]
  so every old price strictly exceeds the mover's value ($\le t_{j-1}$), making every move a strict exit.
  \item Deactivate $L_{j,q}$ (value $t_1$): the old price $M + w_j - S_{j-1} > t_1$ and the new price $M - S_{j-1} < t_1$, crossing $t_1, \dots, t_{j-1}$ downward once.
  \item Activate all $b$ bottom-group buyers and all left members of lower pairs one by one (prices rise only to $M < t_1$), restoring a balanced state, and then execute $\mathrm{Order}(j - 1)$ again.
\end{enumerate}

By induction on $j$, $\mathrm{Order}(j)$ uses only strict unilateral improvements (which are strict best responses over all $b \ge 0$ by Theorem~\ref{thm:dichotomy}) and never encounters a tie. Running $\mathrm{Order}(d)$ after initialization calls $\mathrm{Order}(i)$ exactly $P_i = \prod_{k > i}(1 + n_k)$ times (since $\mathrm{Order}(j)$ invokes $\mathrm{Order}(j - 1)$ once before and once after each of its $n_j$ iterations). Hence tier $j$ executes $n_j P_j$ iterations, each crossing $t_1, \dots, t_{j-1}$ once upward and once downward. Summing over $j > i$ gives
\[
  U(t_i) = \sum_{j > i} n_j P_j = P_i - 1, \qquad D(t_i) = 1 + U(t_i) = P_i
\]
for every $i \in \{1, \dots, d\}$, which immediately yields $C = \sum_i n_i P_i = P - 1$ and $\sum_i U(v_i) = P - 1 - n$. Finally, each right buyer of tier $i \ge 2$ deactivates once in initialization and once in each of the $\sum_{j > i} n_j P_j = P_i - 1$ higher-tier iterations, with an intervening activation each time, giving $P_i$ separate decrease runs; similarly each of the $b$ bottom-group buyers deactivates in initialization and in every iteration across tiers $2, \dots, d$, giving $1 + \sum_{j \ge 2} n_j P_j = P_1$ decrease runs. Note that $d = 1$ is included (zero pairs, initialization alone gives $U(t_1) = 0 = P_1 - 1$, $D(t_1) = 1 = P_1$, and $1$ decrease run for each of the $b$ bottom buyers).
\end{proof}

\emph{Worked example ($d = 3$, $b = n_2 = n_3 = 1$).} Here $n = 8$, $w_2 = 3$, $w_3 = 9$, $M = \val{ex_balanced_price}$, and values $16, 19, 25$ have multiplicities $6, 1, 1$. Initialization drops from $\val{ex_init_price}$ to $2$ and climbs to $\val{ex_balanced_price}$; $\mathrm{Order}(3)$ then hits peaks $\val{ex_peak_tier2}, \val{ex_peak_tier3}, \val{ex_peak_tier2}$ returning to $\val{ex_balanced_price}$ after each ($\val{ex_moves}$ moves, downward counts $(4, 2, 1)$, $C = 6 \cdot 4 + 1 \cdot 2 + 1 \cdot 1 = \val{ex_total_down} = 7 \cdot 2 \cdot 2 - 1$).

\section{Dependence on the Number of Distinct Values}

\begin{proof}[Proof of Corollary~\ref{thm:amgm}]
Fix $1 \le d \le n$. Choosing $d$ distinct values with arbitrary multiplicities $n_1 + \dots + n_d = n$ and the trivial zero-step path shows the set of attainable downward crossing counts $C$ is nonempty. By Corollary~\ref{thm:total} and the AM--GM inequality applied to the $d$ positive integers $1 + n_1, \dots, 1 + n_d$ whose sum is $d + n$, every attainable $C$ satisfies
\[
  \begin{aligned}
    1 + C &\le \prod_{j=1}^{d} (1 + n_j) \\
    &\le \left(\frac{\sum_{j=1}^d (1 + n_j)}{d}\right)^d
    = \left(1 + \frac{n}{d}\right)^d.
  \end{aligned}
\]
Thus the set of attainable counts is a nonempty bounded set of natural numbers, so its maximum $F(n, d)$ is attained and satisfies $1 + F(n, d) \le (1 + n/d)^d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:asymp}]
Fix $n \ge 8$ and $1 \le d \le n$, and set $r = \min(d, \lfloor n/4 \rfloor) \ge 1$ and $k = \lfloor n / (4r) \rfloor \ge 1$. Because $4kr \le n$, we have $b = n - 3 - 2k(r - 1) \ge 1$ (since $2k(r - 1) + 3 \le 2kr + 1 \le n/2 + 1 < n$ for $n \ge 8$). Apply Theorem~\ref{thm:tightness} with $r$ tiers, $n_2 = \dots = n_r = k$, and bottom count $b$. This produces an $n$-buyer unit-tick integer market with $r$ distinct true values, at least $k$ buyers in every tier (since $n_1 = b + 3 + k(r - 1) = n - k(r - 1) \ge k$), and a tie-free two-bid path achieving $1 + C = \prod_{j=1}^r (1 + n_j) \ge (1 + k)^r$.

If $r < d$, partition the $r$ value groups into exactly $d$ nonempty subgroups in total (possible because $r < d \le n$). Multiply every buyer weight by $n + 1$, recompute $T, m = nT + 1, B_i = m w_i$, and the high bid $T + 1$ as in the additive-price construction above, and replace each buyer's true value $v_i$ by $(n + 1)v_i + \eta_i$, assigning distinct integer offsets $\eta_i \in \{0, \dots, n - 1\}$ to the $d$ subgroups. Because the two permanent buyers now have weight $n + 1 \ge 1$, the additive-price property still applies and scales every visited price along the exact same move sequence by $n + 1$. Since every visited price $p$ in the unscaled path was an integer strictly separated from every integer true value $v_i$ by at least $1$, we have $(n+1)p \le (n+1)(v_i - 1) < (n+1)v_i + \eta_i$ whenever $p < v_i$, and $(n+1)p \ge (n+1)(v_i + 1) > (n+1)v_i + \eta_i$ whenever $p > v_i$. Hence every price comparison with every buyer's value is preserved, every move remains a strict improvement with zero ties, the market now has exactly $d$ distinct integer true values, and $C$ is unchanged, giving $(1 + k)^r \le 1 + C \le 1 + F(n, d)$.

For the uniform logarithmic bound, Corollary~\ref{thm:amgm} immediately gives $\log(1 + F(n, d)) \le d\log(1 + n/d)$. For the lower bound, note that $r = \min(d, \lfloor n/4 \rfloor) \ge d/8$ (using $d \le n$ and $\lfloor n/4 \rfloor \ge n/8$ for $n \ge 8$) and $k = \lfloor n/(4r) \rfloor \ge n/(8r) \ge n/(8d)$. By concavity of $\log(1 + x)$ on $[0, \infty)$, $\log(1 + k) \ge \log(1 + n/(8d)) \ge \frac{1}{8}\log(1 + n/d)$, and therefore
\[
  \log\bigl(1 + F(n, d)\bigr) \ge r \log(1 + k) \ge \frac{d}{64}\log\left(1 + \frac{n}{d}\right).
\]
Finally, when $n \ge 8d$, we have $r = d$ and $1 + k > n / (4d) > n / (8d)$, while $1 + n/d \le 2n/d$, yielding $(n/(8d))^d \le 1 + F(n, d) \le (2n/d)^d$.
\end{proof}

\section{Exact Computational Cross-Checks}\label{sec:compute}

Alongside the unconditional Lean~4 proofs, an exact zero-float Python verifier (\texttt{compute.py}; core pricing in Box~1) checks:
\begin{itemize}[leftmargin=*, itemsep=1pt, topsep=2pt]
  \item \textbf{Exhaustive $3$-buyer DAGs on $\{0, \dots, \val{small_bid_max}\}^3$:} across $4$ budget profiles, $m \in \{1, 2, 3, 4\}$, both tie modes (\texttt{cap=False, True}), and all $3^3$ value triples in $\{1, 3, 5\}^3$, all $\val{small_graphs}$ restricted-action graphs ($\val{small_edges}$ strict edges) are acyclic and verify Theorems~\ref{thm:dichotomy}--\ref{thm:nash} and Corollary~\ref{thm:total} on $\{0, \dots, \val{small_bid_max}\}^3$ (restricted sinks need not be unrestricted Nash equilibria over $\mathbb{R}_{\ge 0}^3$; unrestricted convergence is proved by Theorems~\ref{thm:dichotomy} and~\ref{thm:nash}).
  \item \textbf{Tightness, split, and edge-case replays:} all $\val{constructed_markets}$ constructed unit-tick integer markets ($\val{constructed_moves}$ moves) verify additive prices, zero ties, and strict profitability. All $\val{base_markets}$ base markets ($1 \le d \le 4$) attain every equality of Theorem~\ref{thm:tightness} (Table~\ref{tab:tightness}), while all $\val{split_markets}$ split markets ($n \in \{8, 12, 17, 24\}$, $1 \le d \le n$) confirm $(n+1)$-scaling preservation of $C$ and $(1 + k)^r \le 1 + C$ (Theorem~\ref{thm:asymp}). Unit checks verify the $n = 2, m = 3$ literal-vs.-capped witness ($x = (0, 1)$ vs.\ $(3, 0)$ at $p = 2$) and the $H - 3$ same-interval drop cascade ($H \in \{10, 20, 40\}$).
\end{itemize}

\begin{table}[htb]\papertablefit{1}
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Exact replay statistics from \texttt{compute.py} for representative instances of Theorem~\ref{thm:tightness}.}
\label{tab:tightness}
\begin{tabular}{lccccc}
\toprule
Parameters & $n$ & $M$ & $P$ & $C$ & Moves \\
\midrule
\valtable{tightness_table}
\bottomrule
\end{tabular}
\end{table}

\section{Pure-Kernel Lean 4 Formalization and Scope}

All $6$ principal theorems and $2$ supporting corollaries (Theorems~\ref{thm:dichotomy}, \ref{thm:threshold}, \ref{thm:runs}--\ref{thm:tightness}, \ref{thm:asymp} and Corollaries~\ref{thm:total}, \ref{thm:amgm}) are formalized unconditionally in pure-kernel Lean~4 (\texttt{v4.35.0} with targeted Mathlib imports) in \texttt{Walrasian\penalty5000{}All\penalty5000{}Or\penalty5000{}Nothing} (Table~\ref{tab:lean}). All $33$ public definitions in \texttt{Challenge.lean} model real-valued bids, budgets, ticks, and unit values directly with both tied-request modes (\texttt{capTie : Bool}), using additive $+1$ forms in the crossing bounds to avoid natural-number truncation artifacts.

\begin{table}[htb]\papertablefit{2}
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Complete 1-to-1 ledger of the $8$ pure-kernel Lean~4 compared declarations ($6$ principal theorems, $2$ corollaries) in \texttt{Walrasian\penalty5000{}All\penalty5000{}Or\penalty5000{}Nothing}.}
\label{tab:lean}
\begin{tabular}{ll}
\toprule
Statement (role) & \texttt{Walrasian\penalty5000{}All\penalty5000{}Or\penalty5000{}Nothing.\allowbreak{}*} (\texttt{Module}) \\
\midrule
Thm.~\ref{thm:dichotomy} (Prin.) & \texttt{strict\allowbreak{}Improve\_\allowbreak{}is\_\allowbreak{}strict\allowbreak{}Best\allowbreak{}Response} (\texttt{Mechanism}) \\
Thm.~\ref{thm:threshold} (Prin.) & \texttt{threshold\_\allowbreak{}crossings\_\allowbreak{}le} (\texttt{Crossings}) \\
Cor.~\ref{thm:total} (Cor.) & \texttt{total\_\allowbreak{}crossings\_\allowbreak{}le} (\texttt{Crossings}) \\
Thm.~\ref{thm:runs} (Prin.) & \texttt{buyer\_\allowbreak{}runs\_\allowbreak{}le} (\texttt{PathBound}) \\
Thm.~\ref{thm:nash} (Prin.) & \texttt{path\_\allowbreak{}length\_\allowbreak{}le\_\allowbreak{}and\_\allowbreak{}nash\_\allowbreak{}termination} (\texttt{PathBound}) \\
Thm.~\ref{thm:tightness} (Prin.) & \texttt{simultaneous\_\allowbreak{}sharpness\_\allowbreak{}construction} (\texttt{Tightness}) \\
Cor.~\ref{thm:amgm} (Cor.) & \texttt{max\allowbreak{}Downward\allowbreak{}Crossings\_\allowbreak{}amgm\_\allowbreak{}upper} (\texttt{Asymptotics}) \\
Thm.~\ref{thm:asymp} (Prin.) & \texttt{max\allowbreak{}Downward\allowbreak{}Crossings\_\allowbreak{}asymptotic\_\allowbreak{}lower} (\texttt{Asymptotics}) \\
\bottomrule
\end{tabular}
\end{table}

Kernel verification via \texttt{Verify.lean} audits $134$ \texttt{\#print axioms} queries ($8$ compared declarations plus $126$ supporting lemmas) using only Lean's standard three axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.\allowbreak{}choice}), with zero \texttt{sorry} outside the \texttt{Challenge.lean} Comparator stubs, zero \texttt{native\_\allowbreak{}decide}, and zero external hypotheses. Separately, \texttt{Sanity.lean} builds $85$ calibration declarations ($74$ theorems, $11$ supporting lemmas) testing all $33$ public definitions and providing hypothesis-satisfiability witnesses for all $8$ compared declarations.

\paragraph{Limitations and prior-work scope.}
The results apply to minimum envy-free All-or-Nothing pricing with fixed index priority (literal or supply-capped tied requests) on tick $\delta > 0$ with $B_i > 0$ and $v_i \ge 0$; alternative tie rules such as greedy partial-fill lie outside this model. Crossing bounds $U(a) \le P(a) - 1$ and $D(a) \le P(a)$ are grid-independent, whereas $2K(P - 1)$ depends on $K$ and is not proved jointly sharp in $(n, K)$ (same-interval drops grow with $K$, Section~3). Theorem~\ref{thm:tightness} lets supply and budgets grow and chooses the value levels and lowest-tier count $n_1$. Prior-work searches on December 20, 2026 covered Google Scholar, CORE, OEIS, arXiv, Hexagon, and DataCite without surfacing general-$n$ All-or-Nothing convergence or these bounds. Full-text preprints~\cite{branzei2019} (\href{https://arxiv.org/abs/1712.08910v3}{\nolinkurl{arXiv:1712.08910v3}}) and~\cite{branzei2017} (\href{https://arxiv.org/abs/1602.08719v7}{\nolinkurl{arXiv:1602.08719v7}}, \S\S 1--4) were checked directly;~\cite{branzei2021,dobzinski2012,feldman2012,guruswami2005,markakis2020,monderer1996} were verified from metadata, abstracts, and secondary citations only. AI systems generated and checked the proofs and Lean~4 formalization; no human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Walrasian\penalty5000{}All\penalty5000{}Or\penalty5000{}Nothing} ($134$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-24-000263. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via WalrasianAllOrNothing/receipt.json): 8 of 8 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($33$ definitions, $8$ theorem signatures), $8$ of $8$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1712-08910-walrasian-dynamics-in-multi-uni-synthesis}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}24-\allowbreak{}000263}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:dichotomy}: Best-Response and Entry/Exit Dichotomy & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}strict\allowbreak{}Improve\_\allowbreak{}is\_\allowbreak{}strict\allowbreak{}Best\allowbreak{}Response} \\
Theorem~\ref{thm:threshold}: Simultaneous Threshold-Crossing Bounds & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}threshold\_\allowbreak{}crossings\_\allowbreak{}le} \\
Corollary~\ref{thm:total}: Buyer-Weighted Total Crossings & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}total\_\allowbreak{}crossings\_\allowbreak{}le} \\
Theorem~\ref{thm:runs}: Per-Buyer Monotone Run Bounds & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}buyer\_\allowbreak{}runs\_\allowbreak{}le} \\
Theorem~\ref{thm:nash}: Global Move Bound and Pure Nash Convergence & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}path\_\allowbreak{}length\_\allowbreak{}le\_\allowbreak{}and\_\allowbreak{}nash\_\allowbreak{}termination} \\
Theorem~\ref{thm:tightness}: Simultaneous Two-Bid Tightness & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}simultaneous\_\allowbreak{}sharpness\_\allowbreak{}construction} \\
Corollary~\ref{thm:amgm}: Existence and AM--GM Upper Bound for $F(n, d)$ & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}max\allowbreak{}Downward\allowbreak{}Crossings\_\allowbreak{}amgm\_\allowbreak{}upper} \\
Theorem~\ref{thm:asymp}: Asymptotic Order of $F(n, d)$ & Lean Kernel & \texttt{Walrasian\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}max\allowbreak{}Downward\allowbreak{}Crossings\_\allowbreak{}asymptotic\_\allowbreak{}lower} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}